\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\definecolor{ink}{HTML}{184D63}
\definecolor{bluec}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Spin correlations of the critical three-state Potts model in Jordan domains},pdfauthor={Yan Ru Pei},pdfkeywords={Potts model, random-cluster model, connection probabilities, spin correlations, conformal covariance, conformal loop ensemble}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\CR}{\operatorname{CR}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\free}{\phi}
\newcommand{\wir}{\phi^{\mathrm w}}
\newcommand{\Gb}{\Gamma^{\partial}}
\newcommand{\cW}{\mathcal W}
\newcommand{\cT}{\mathcal T}
\newcommand{\tQ}{Q_{1,\partial}}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\out}{\infty}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\title{\bfseries Spin correlations of the critical three-state Potts model\\ in Jordan domains}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25582967}}
\begin{document}
\maketitle
\begin{abstract}
We consider the critical three-state Potts model on the square lattice in a bounded Jordan domain, with free boundary conditions or with one spin value fixed on the whole boundary. We show that all correlations of the spins at distinct interior points, divided by a power of the magnetization at the centre of a disc, have scaling limits. The limits are conformally covariant with exponent \(2/15\) at every point. The proof is for the critical random-cluster model with real cluster weight \(1\le q<4\), where we obtain the limits of all connection probabilities between points and the boundary. For the probability that a point is connected to the boundary the limits are explicit powers of the conformal radius. The ratio of this probability for free and for wired boundary conditions converges to \(\sqrt q\tan(\pi(\kappa-4)/8)\) with \(\kappa=4\pi/\arccos(-\sqrt q/2)\), for every point and every domain. The proof combines a mixing theorem for the random-cluster model near a point with the convergence of its loops in Jordan domains. For \(q\ne2\) we know this convergence only from a theorem on the loops in the whole plane in a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. We take the theorem as given. The mixing theorem and the step from the plane to Jordan domains are from earlier preprints of the author, which are not refereed either.
\end{abstract}

\section{Introduction}

\subsection{Results}

For the critical Ising model Chelkak, Hongler and Izyurov \cite{CHI} proved that the spin correlations in a planar domain have conformally covariant scaling limits. For the four-state Potts model this was proved recently by Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM}. Here we consider the three-state Potts model.

\paragraph{The models.} Let \(1\le q<4\) be real and \(p=\sqrt q/(1+\sqrt q)\). The critical random-cluster model on a finite graph gives a set \(\omega\) of open edges a probability proportional to \(p^{|\omega|}(1-p)^{|\omega^c|}q^{k(\omega)}\), where \(k(\omega)\) is the number of clusters. We write \(u\conn v\) if \(u\) and \(v\) are in the same cluster. Let
\[
\kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6],\qquad \xi=\frac{(8-\kappa)(3\kappa-8)}{32\kappa}.
\]
For \(q=1,2,3\) we have \(\kappa=6,\frac{16}3,\frac{24}5\) and \(\xi=\frac5{48},\frac18,\frac2{15}\).

\paragraph{Domains.} The \emph{discrete domain} with boundary loop \(\lambda\), a simple loop of edges in \(\varepsilon\Z^2\), is the graph of all edges enclosed by \(\lambda\), the edges of \(\lambda\) included. Discrete domains \(D_n\subset\varepsilon_n\Z^2\) with boundary loops \(\lambda_n\) \emph{converge to} the bounded Jordan domain \(D\) if \(\varepsilon_n\to0\) and \(\lambda_n\to\partial D\) uniformly up to reparametrization. Let \(\free_n\) be the critical random-cluster measure on \(D_n\) with free boundary conditions.

For a finite set \(S\) of vertices of \(\varepsilon\Z^2\) let \(\wir_S\) be the critical random-cluster measure on all edges with an end in \(S\), where all vertices outside \(S\) are identified with one vertex \(\out\), the \emph{outside}. The \emph{wired} model on \(D_n\) is \(\wir_n=\wir_{S_n}\), where \(S_n\) is the set of vertices strictly inside \(\lambda_n\). (Edges between two vertices of \(\lambda_n\) do not matter here.)

\paragraph{Normalization.} Let \(\D\) be the open unit disc, \(U_\varepsilon=\varepsilon\Z^2\cap\D\), and
\[
\varpi(\varepsilon)=\wir_{U_\varepsilon}[0\conn\out],\qquad \varpi_n=\varpi(\varepsilon_n).
\]
For \(q=3\) this is \(\E[\sigma_0]\), with \(\sigma\) as in \eqref{eq:sigma}, for the Potts model in the disc with one spin value fixed outside.

\paragraph{Connection events.} Let \(m\ge1\). Let \(Q\) be a partition of \(\{1,\dots,m,\partial\}\), where \(\partial\) is a symbol for the boundary, such that no \(\{j\}\) with \(j\le m\) is a block. The block \(\{\partial\}\) is allowed, and it carries no condition. For vertices \(x_1,\dots,x_m\) let \(C(Q)\) be the event that for every block \(b\ne\{\partial\}\) the points \(x_j\), \(j\in b\setminus\{\partial\}\), are in one cluster, and that this cluster contains a vertex of \(\lambda_n\), or \(\out\) in the wired model, if \(\partial\in b\). Different blocks can be in the same cluster. For \(m=1\) the only partition is \(\tQ=\{\{1,\partial\}\}\).

For \(q\ne2\) all results of this paper rest on Theorem~1.1(ii) of the preprint \cite{OAI}, whose proof is disputed, see Section~\ref{sec:status}.

\begin{theorem}[{for \(q\ne2\) based on \cite{OAI}, see Section~\ref{sec:status}}]\label{th:main}
Let \(1\le q<4\), let \(D_n\) converge to \(D\), let \(z_1,\dots,z_m\in D\) be distinct, and let \(x_j=x_j^n\) be vertices of \(D_n\) with \(x_j\to z_j\). For every partition \(Q\) as above
\[
\frac{\free_n[C(Q)]}{\varpi_n^m}\longrightarrow P^D_Q(z)\in(0,\infty),\qquad
\frac{\wir_n[C(Q)]}{\varpi_n^m}\longrightarrow W^D_Q(z)\in(0,\infty).
\]
The limits do not depend on the approximations, and they are continuous in \(z=(z_1,\dots,z_m)\). If \(f:D\to D'\) is a conformal map between bounded Jordan domains, then
\[
P^{D'}_Q(f(z))=\prod_{j=1}^m|f'(z_j)|^{-\xi}\,P^D_Q(z),
\]
and the same holds for \(W\). Moreover \(\varpi(\varepsilon)=\varepsilon^{\xi+o(1)}\) as \(\varepsilon\to0\).
\end{theorem}

For one point the limits are explicit. Let \(\CR(z,D)=|g'(0)|\) for a conformal map \(g:\D\to D\) with \(g(0)=z\).

\begin{theorem}[{for \(q\ne2\) based on \cite{OAI}, see Section~\ref{sec:status}}]\label{th:one}
In the setting of Theorem~\ref{th:main} with \(m=1\), let \(x\to z\in D\). Then
\[
\frac{\wir_n[x\conn\out]}{\varpi_n}\to\CR(z,D)^{-\xi},\qquad
\frac{\free_n[x\conn\lambda_n]}{\varpi_n}\to c(q)\CR(z,D)^{-\xi},\qquad
c(q)=\sqrt q\,\tan\frac{\pi(\kappa-4)}8 .
\]
\end{theorem}

So \(\free_n[x\conn\lambda_n]/\wir_n[x\conn\out]\to c(q)\) for every domain and every point. For \(q=1\) the two events and the two measures are the same, and indeed \(c(1)=1\). We have \(c(2)=\sqrt{2/3}\approx0.816\) and \(c(3)=\sqrt3\tan\frac\pi{10}\approx0.563\), and \(c(q)\to0\) as \(q\to4\). By Theorem~\ref{th:one} one can also remove the normalization \(\varpi_n\) from Theorem~\ref{th:main}.

\begin{corollary}[{for \(q\ne2\) based on \cite{OAI}, see Section~\ref{sec:status}}]\label{co:ratio}
In the setting of Theorem~\ref{th:main}
\[
\frac{\free_n[C(Q)]}{\prod_j\wir_n[x_j\conn\out]}\longrightarrow P^D_Q(z)\prod_{j=1}^m\CR(z_j,D)^{\xi},
\]
and the limit is invariant under conformal maps. The same holds for \(\wir_n[C(Q)]\) and \(W\).
\end{corollary}

Now let \(q=3\). The critical three-state Potts model on \(D_n\) gives a configuration \(\alpha\) of spins \(\alpha_x\in\{0,1,2\}\) on the vertices a weight \((1-p)^{M(\alpha)}\), where \(M(\alpha)\) is the number of edges whose ends have different spins. The \emph{fixed} boundary condition is \(\alpha=0\) on \(\lambda_n\). Let
\begin{equation}\label{eq:sigma}
\sigma_x=e^{2\pi i\alpha_x/3}.
\end{equation}

\begin{theorem}[{based on \cite{OAI}, see Section~\ref{sec:status}}]\label{th:potts}
In the setting of Theorem~\ref{th:main} let \(k\in\{1,2\}^m\). For the critical three-state Potts model on \(D_n\) with free or with fixed boundary conditions
\[
\varpi_n^{-m}\,\E\Bigl[\prod_{j=1}^m\sigma_{x_j}^{k_j}\Bigr]
\]
converges to a finite limit, which is conformally covariant as in Theorem~\ref{th:main} with exponent \(\frac2{15}\). With fixed boundary conditions the limit is positive, and for \(m=1\) it is \(\CR(z_1,D)^{-2/15}\). With free boundary conditions the limit is positive if \(\sum_jk_j\) is divisible by \(3\), and otherwise the expectation is \(0\).
\end{theorem}

Since \(\sigma_x^2=\overline{\sigma_x}\) and \(1[\alpha_x=j]-\frac13=\frac13\sum_{k=1,2}e^{-2\pi ijk/3}\sigma_x^k\), this covers all correlations of the variables \(1[\alpha_x=j]-\frac13\) at distinct points.

\subsection{Status of the input}\label{sec:status}

The input is the convergence of the loops of the random-cluster model with free boundary conditions in Jordan domains to a nested conformal loop ensemble (Theorem~\ref{th:loops}). For \(q=2\) this is known by \cite{Smi10,KS19,KS16}, as stated in \cite[Section~2.5]{KSL}. For \(1\le q<4\) it is proved in \cite{Jordan} from Theorem~1.1(ii) of the preprint \cite{OAI}, on the loops in the whole plane. Neither \cite{Jordan} nor \cite{OAI} has been refereed. We take the theorem as given. Our own AI-assisted check of its proof, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the theorem. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out. A second unrefereed input, for all \(q\), is the mixing theorem (Lemma~\ref{le:mix}), which is proved in the appendix of our paper \cite{Plane}. This proof does not use \cite{OAI}. The results of \cite{Plane} on the plane use a companion preprint \cite{OAI2} of OpenAI, which states the same theorem on the loops. For \(q<4\) its proof contains the same estimate (9.7), which is disputed for \cite{OAI}, as we explain now.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point (called \(p\) there). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The audit takes the remark in \cite{OAI} that the finitely many local terms of an insertion cost only a constant to cover the function itself. We read it as a remark on the terms which remain after differences. In \cite{OAI2} the audit found no gap, but it did not check this estimate there, and it says that the companion papers probably share it. The point is disputed, and for \(q\ne2\) all results of the present paper depend on it. Our check does not replace peer review.

\subsection{Earlier work and idea of the proof}

\paragraph{Earlier work.} In the plane, connection probabilities have conformally covariant limits for site percolation on the triangular lattice \cite{Camia}, for \(q=2\) \cite{CF}, and, from the theorem on the loops in the version of \cite{OAI2}, for \(1\le q<4\) \cite{Plane}. In domains Camia \cite[Theorems~1.4 and~1.5]{Camia} treats, for site percolation on the triangular lattice, the event that all points are in one cluster and sums over partitions into even blocks, Camia and Feng \cite{CF} treat \(q=2\), and Averous et al.\ \cite[Corollaries~1.3 and~1.4]{ADHLM} treat \(q=4\) with free boundary conditions, in all simply connected domains. Camia and Feng also remark that convergence to a conformal loop ensemble would extend their results to other \(q\), with the one-arm probability as normalization. We follow this idea. For one point the wired limit in Theorem~\ref{th:one}, a constant times \(\CR(z,D)^{-\xi}\), is known for \(q=2\) \cite{CHI}, \cite[Theorem~1.3]{CF} and for site percolation on the triangular lattice \cite[Theorem~2.1]{Camia24}. We do not know of an earlier proof for domains and \(1<q<4\), \(q\ne2\), or of an earlier appearance of the constant \(c(q)\). The two-point functions in the half-plane were predicted by Downing, Jacobsen, Nivesvivat and Saleur \cite{DJNS} for free and for wired boundary conditions, and disc two-point functions of conformal loop ensembles were derived in \cite{JSW}. We do not identify the limits for \(m\ge2\).

\paragraph{Idea.} The probability that lattice points are connected tends to \(0\), so it cannot be read off from the limit of the loops. We compare it with the probability that small balls around the points are connected. By the mixing theorem the ratio of the two is a product of local factors, up to a small error. The factors do not depend on the domain or on the boundary condition. So the same factors occur for the point \(0\) in the disc, and they are removed by the normalization. The events with balls pass to the limit. The exponent \(\xi\) comes from the law of the conformal radius of the loops, found by Schramm, Sheffield and Wilson \cite{SSW}, and the constant \(c(q)\) from the law of the conformal radius on the event that the loop touches the boundary, found by Ang, Sun, Yu and Zhuang \cite{ASYZ}.

For the wired model there is one more step. By duality the convergence of the loops gives the limits if the wired domain is the dual of a free one. Other wired domains lie between two such domains, and the connection probabilities are monotone in the domain (Lemma~\ref{le:mono}).

Our method does not cover \(q=4\), points on the boundary, or mixed boundary conditions.

\section{Inputs}\label{sec:inputs}

We write \(B_r(z)\) for the open disc and \(\Lambda_r(x)=x+[-r,r]^2\). Constants \(C,c>0\) depend on \(q\) only, if nothing else is said, and can change from line to line. The random-cluster measures here are positively associated, and they increase stochastically if vertices are identified \cite{Grimmett}. The dual of an edge is \emph{dual-open} if the edge is closed.

\subsection{Mixing near a point}

\begin{lemma}[{\cite[Lemma~A.1]{Plane}}]\label{le:mix}
There are \(K,C,c>0\) with the following property. Let \(u\ge\varepsilon\), \(v-\varepsilon\ge Ku\), let \(B\ne\emptyset\) be a set of vertices in \(\Lambda_u(0)\) and \(X\ge0\) a function of the edges in \(\Lambda_u(0)\). There is a number \(\theta=\theta(\varepsilon,u,v,B,X)\) such that the following holds for every finite graph \(G\subset\varepsilon\Z^2\), every vertex \(x\) with \(\Lambda_v(x)\subset G\), and every boundary condition, that is, identification of vertices of \(G\) outside \(\Lambda_v(x)\).

Let \(\omega'\) be the configuration on the edges of \(G\) which are not in \(\Lambda_v(x)\). Let \(T\) be a union of clusters of \(\omega'\) which do not meet \(\Lambda_{v-\varepsilon}(x)\), where clusters are formed with the identifications, and let \(\cW\ge0\). Suppose that \(T\) and \(\cW\) are functions of \(\omega'\). Then
\[
\E\bigl[X_x\,1\{B+x\conn T\}\,\cW\bigr]=\bigl(1+O((u/v)^c)\bigr)\,\theta\;\E\bigl[1\{B+x\conn T\}\,\cW\bigr],
\]
where \(X_x\) is \(X\) moved to \(x\).
\end{lemma}

\begin{proof}
Given all edges outside \(\Lambda_{v-\varepsilon}(x)\) and \(B+x\conn T\), the law of the configuration in \(\Lambda_{v-\varepsilon}(x)\) is a random-cluster measure conditioned on a connection from \(B+x\) to a set outside. We use the first statement of \cite[Lemma~A.1]{Plane}, on two finite graphs with boundary conditions, sets outside and configurations outside, at the scale \(v-\varepsilon\). It says that the expectations of \(X_x\) under any two such laws agree up to a factor \(1+O((u/(v-\varepsilon))^c)\), also for different \(G\), \(x\) and boundary conditions. Here \(v\le2(v-\varepsilon)\), if \(K\ge1\). Let \(\theta\) be the expectation of \(X\) for the graph \(\Lambda_v(0)\) with free boundary conditions, given that \(B\) is connected to a vertex outside \(\Lambda_{v-\varepsilon}(0)\). It depends on \((\varepsilon,u,v,B,X)\) only. We compare with \(\theta\) and integrate.
\end{proof}

We use the crossing estimates of Duminil-Copin, Manolescu and Tassion \cite{DMT}. They hold for \(1\le q<4\), uniformly in the boundary conditions, and also for quads with sides on the boundary of a discrete domain. One consequence is that, for \(\varepsilon\le r<R\), and given the configuration outside \(\Lambda_R(x)\) and any boundary condition,
\begin{equation}\label{eq:arm}
\text{a dual-open crossing of }\Lambda_R(x)\setminus\Lambda_r(x)\text{ has probability at most }C(r/R)^c,\text{ if }\Lambda_R(x)\subset G .
\end{equation}

\subsection{Loops}

A loop is a closed curve, up to reparametrization. The \emph{interior} of a loop \(L\) is the set of points not on \(L\) with non-zero winding number, and the \emph{exterior} the set of points not on \(L\) with winding number zero. A loop \(L'\) \emph{lies in} \(L\ne L'\) if it has a point in the interior of \(L\). In the collections below \(L'\) then has no point in the exterior of \(L\). For disjoint simple loops this is clear, and for the limit see the proof of Lemma~\ref{le:sand}.

For a configuration on a discrete domain \(D_n\) replace every vertex and every open edge by a square of side \(\varepsilon_n/2\), centred at the vertex or at the midpoint of the edge. Let \(\Gamma_n\) be the collection of all outer and inner boundaries of the clusters, drawn in this way, and \(\Gb_n\) the collection of the outer boundaries of clusters which contain a vertex of \(\lambda_n\). These are disjoint simple loops. Collections of loops are compared by the matching distance. It is at most \(\delta\) if there is a bijection between a part of one collection and a part of the other such that matched loops have uniform distance at most \(\delta\), up to reparametrization, and all other loops have diameter at most \(\delta\).

\begin{theorem}[{\cite[Theorem~1]{Jordan}; \cite{Smi10,KS19,KS16} for \(q=2\)}]\label{th:loops}
Let \(1\le q<4\), and let \(D_n\) converge to \(D\). Under \(\free_n\) the pair \((\Gamma_n\setminus\Gb_n,\Gb_n)\) converges in law to \((\Gamma\setminus\Gb,\Gb)\), where \(\Gamma\) is a nested \(\CLE_\kappa\) in \(D\) and \(\Gb\) the collection of its loops which meet \(\partial D\).
\end{theorem}

We also use the following facts on the nested \(\CLE_\kappa\) in a Jordan domain. They hold almost surely.
\begin{enumerate}[label=(\alph*)]
\item\label{in:finite} For every \(\delta>0\) there are finitely many loops of diameter at least \(\delta\). No loop is contained in another one as a set \cite[Definition~2.5 and the text after it]{GMQ}.
\item\label{in:once} No two loops contain the same point of \(\partial D\) \cite[Remark~2.13]{KSL}.
\item\label{in:rec} A given point \(z\in D\) lies in the interior of an outermost loop \(L\), and not on any loop. The component \(V\) of \(D\setminus L\) which contains \(z\) is a Jordan domain. Every loop which lies in \(L\) is contained in the closure of one component of the interior of \(L\). Given \(L\), the loops other than \(L\) which are contained in \(\cl V\) form a nested \(\CLE_\kappa\) in \(V\) \cite[Section~2.5]{KSL}.
\item\label{in:ssw} Let \(a(\rho)\) be the probability that no outermost loop of the \(\CLE_\kappa\) in \(\D\) has \(B_\rho(0)\) in its interior. Then \(C^{-1}\rho^{\xi}\le a(\rho)\le C\rho^{\xi}\) for \(0<\rho\le\frac12\) \cite[proof of Theorem~2]{SSW}. We set \(a(\rho)=1\) for \(\rho>1\).
\item\label{in:asyz} Let \(L_0\) be the outermost loop of the \(\CLE_\kappa\) in \(\D\) with \(0\) in its interior, \(V\) the component of \(0\) in \(\D\setminus L_0\), and \(\cT=\{L_0\cap\partial\D\ne\emptyset\}\). For \(\mu>\frac\kappa8-1\) \cite[Theorem~1.2]{ASYZ}
\[
\E\bigl[\CR(0,V)^\mu1_{\cT}\bigr]=\frac{2\cos\bigl(\pi\frac{\kappa-4}\kappa\bigr)\,\sin\bigl(\pi\frac{\kappa-4}{4\kappa}\,h\bigr)}{\sin\bigl(\frac\pi4h\bigr)},\qquad h=\sqrt{(\kappa-4)^2-8\kappa\mu}.
\]
\end{enumerate}

\section{From points to balls}\label{sec:balls}

Let \(0<d\le\frac15\) be such that \(|z_i-z_j|\ge5d\) for \(i\ne j\) and \(\dist(z_j,\partial D)\ge5d\). Fix \(s\in(0,\infty)^m\). In this section \(\phi\) is \(\free_n\), or \(\wir_S\) with a set \(S\) which contains all vertices at distance at most \(4d\) from the \(x_j\). The \emph{boundary} is \(\lambda_n\) or \(\out\), respectively. For \(\rho>0\) let \(B_j\) be the set of vertices in \(B_{s_j\rho}(x_j)\). Let \(Y(Q;s\rho)\) be the event that for every block \(b\ne\{\partial\}\) there is a cluster which meets \(B_j\) for all \(j\in b\setminus\{\partial\}\), and which contains a vertex of the boundary if \(\partial\in b\). Let
\[
a_n(\rho)=\wir_{U_{\varepsilon_n}}[B_\rho(0)\conn\out].
\]

\begin{lemma}\label{le:factor}
For \(\rho\le\rho_0(d,s)\) and \(n\ge n_0(\rho)\)
\[
\frac{\phi[C(Q)]}{\varpi_n^m}=\bigl(1+O((\rho/d)^{c})\bigr)\frac{\phi[Y(Q;s\rho)]}{\prod_{j=1}^ma_n(s_j\rho)},
\]
where the constants in the error term depend on \(q\), \(m\) and \(s\) only.
\end{lemma}

\begin{proof}
Let \(u=\rho\max_js_j\), \(u'=\rho^{2/3}d^{1/3}\) and \(v=\rho^{1/3}d^{2/3}\). For \(0\le k\le m\) let \(H_k\) be the event \(Y(Q;s\rho)\) with the requirement ``contains \(x_j\)'' in place of ``meets \(B_j\)'' for \(j\le k\). So \(H_0=Y(Q;s\rho)\) and \(H_m=C(Q)\). All these events are increasing.

Fix \(k\ge1\), let \(x=x_k\), let \(b_k\) be the block of \(k\), and let \(\omega'\) be the configuration outside \(\Lambda_v(x)\). The requirements with index \(j\ne k\) and the requirement on the boundary are called \emph{far}. They concern sets outside \(\Lambda_d(x)\). The block \(b_k\) has a far requirement, since \(\{k\}\) is not a block. Let \(\cW\) be the indicator that for every block \(b\) other than \(b_k\) and \(\{\partial\}\) a cluster of \(\omega'\) satisfies all requirements of \(b\). Let \(T\) be the union of the clusters of \(\omega'\) which satisfy all far requirements of \(b_k\) and do not meet \(\Lambda_{v-\varepsilon_n}(x)\). (The clusters of \(\omega'\) meet \(\Lambda_v(x)\) in vertices of its boundary only, so the last condition is always satisfied.) Let
\[
H'_{k-1}=\{\cW=1,\ B_k\conn T\},\qquad H'_k=\{\cW=1,\ x\conn T\}.
\]
Then \(H'_i\subset H_i\) for \(i=k-1,k\).

(i) On \(H_i\setminus H'_i\) there is a block whose cluster connects two of its far requirements only through \(\Lambda_v(x)\). So two different clusters of \(\omega'\) cross \(\Lambda_d(x)\setminus\Lambda_v(x)\), and they are separated by a dual-open crossing of this annulus. This is a decreasing event. By positive association and \eqref{eq:arm} the probability of \(H_i\setminus H'_i\) is at most \(C(v/d)^c\phi[H_i]\).

(ii) Let \(X\) be the indicator that \(x\) is connected to a vertex outside \(\Lambda_{u'-\varepsilon_n}(x)\) by open edges in \(\Lambda_{u'}(x)\). Then \(H'_k\subset\{X=1\}\cap H'_{k-1}\). On the difference there is a dual-open crossing of \(\Lambda_{u'-\varepsilon_n}(x)\setminus\Lambda_u(x)\), since the cluster of \(x\) and a cluster which joins \(B_k\) to \(T\) both cross this annulus and are different. The event \(\{X=1\}\cap H'_{k-1}\) is increasing. So the difference has probability at most \(C(u/u')^c\,\phi[X;H'_{k-1}]\).

(iii) By Lemma~\ref{le:mix}, with \(u'\) in place of \(u\), \(\phi[X;H'_{k-1}]=(1+O((u'/v)^c))\,\theta_k\,\phi[H'_{k-1}]\). Here \(\theta_k\) belongs to \(B=B_k-x_k\), which is the set of vertices in \(B_{s_k\rho}(0)\).

Together, \(\phi[H_k]=(1+O((\rho/d)^{c}))\,\theta_k\,\phi[H_{k-1}]\) with a smaller \(c\). The same steps (ii) and (iii), with the same \(u\), \(u'\), \(v\), apply to \(\wir_{U_{\varepsilon_n}}\), the point \(0\), \(T=\{\out\}\) and \(\cW=1\). They give \(\varpi_n=(1+O((\rho/d)^{c}))\,\theta_k\,a_n(s_k\rho)\) with the same number \(\theta_k\). We divide, and multiply over \(k\).
\end{proof}

\section{The events with balls in the limit}\label{sec:limit}

The \emph{depth} of a loop \(L\) in a collection is the number of loops in which it lies, plus one. The \emph{children} of \(L\) are the loops in \(L\) which do not lie in another loop in \(L\). In \(\Gamma_n\) the loops of odd depth are the outer boundaries of the clusters, and the children of the outer boundary of a cluster are its inner boundaries. We add a loop \(L_\partial\) of depth \(0\), which is \(\partial D\), or the outer boundary of the drawing of \(D_n\) itself. Its children are the outermost loops.

\begin{figure}[b]
\centering
\begin{tikzpicture}[scale=0.95]
\filldraw[fill=bluec,draw=ink,line width=0.9pt] plot[smooth cycle,tension=0.8] coordinates {(-4,0.1) (-3,1.5) (-1.1,1.75) (0.6,1.35) (2.4,1.7) (3.8,0.5) (3.2,-1.1) (1.2,-1.55) (-0.8,-1.2) (-2.8,-1.45)};
\filldraw[fill=white,draw=ink,line width=0.9pt] plot[smooth cycle,tension=0.8] coordinates {(-2.6,0.2) (-1.7,0.95) (-0.6,0.6) (-0.8,-0.4) (-2,-0.6)};
\filldraw[fill=white,draw=ink,line width=0.9pt] plot[smooth cycle,tension=0.8] coordinates {(1.1,0.1) (2.0,0.8) (2.9,0.2) (2.3,-0.7) (1.4,-0.6)};
\draw[line width=0.7pt] (-3.95,0.45) circle (0.42) node[left=11pt] {\footnotesize \(1\)};
\draw[line width=0.7pt] (0.25,0.2) circle (0.42) node[below=11pt] {\footnotesize \(2\)};
\draw[line width=0.7pt] (2.75,0.35) circle (0.36) node[above right=8pt] {\footnotesize \(3\)};
\draw[line width=0.7pt,dashed] (-1.6,0.2) circle (0.42) node {\footnotesize \(4\)};
\draw[line width=0.7pt,dashed] (4.75,-0.75) circle (0.42) node {\footnotesize \(5\)};
\node[ink] at (0.9,1.85) {\(L\)};
\end{tikzpicture}
\caption{A loop \(L\) of odd depth with two children. The cluster is shaded. The loop \(L\) serves the discs \(1\), \(2\) and \(3\), but not the discs \(4\) and \(5\).}
\label{fig:serve}
\end{figure}

We say that \(L\) \emph{serves} a disc \(B\) if \(B\) is not contained in the exterior of \(L\), and not contained in the interior of a child of \(L\) (Figure~\ref{fig:serve}). A loop which serves \(B\) serves every larger disc. If \(\ell\) is the outer boundary of a cluster \(A\) of \(\Gamma_n\), then every point of the plane which is neither in the exterior of \(\ell\) nor in the interior of a child of \(\ell\) has distance at most \(2\varepsilon_n\) from a vertex of \(A\). So for every \(y\)
\begin{equation}\label{eq:serve}
\begin{aligned}
&\text{if \(A\) has a vertex in \(B_\rho(y)\), then \(\ell\) serves \(B_{\rho}(y)\),}\\
&\text{if \(\ell\) serves \(B_\rho(y)\), then \(A\) has a vertex in \(B_{\rho+2\varepsilon_n}(y)\).}
\end{aligned}
\end{equation}
For the second line note that the exterior of \(\ell\) and the interiors of its children are disjoint open sets. If \(\ell\) serves \(B_\rho(y)\), then none of them contains this disc, which is connected, so they do not cover it.

For \(\rho\in(0,\infty)^m\) let \(F^D_Q(\rho;z)\) be the probability for the nested \(\CLE_\kappa\) in \(D\) that for every block \(b\ne\{\partial\}\) there is a loop \(L\) of odd depth which serves \(B_{\rho_j}(z_j)\) for all \(j\in b\setminus\{\partial\}\), with \(L\in\Gb\) if \(\partial\in b\). This function is non-decreasing in every \(\rho_j\).

\begin{lemma}\label{le:sand}
Let \(\rho_j^-<\rho_j<\rho_j^+\), and suppose that the closed discs of radius \(\rho_j^+\) around the \(z_j\) are disjoint and contained in \(D\). Then
\[
F^D_Q(\rho^-;z)\le\liminf_n\free_n[Y(Q;\rho)]\le\limsup_n\free_n[Y(Q;\rho)]\le F^D_Q(\rho^+;z).
\]
\end{lemma}

\begin{proof}
By Theorem~\ref{th:loops} and Skorokhod's theorem we can assume that the collections converge almost surely. Let \(\delta>0\) be smaller than the distances between the discs, their distances to \(\partial D\), and their radii \(\rho_j^\pm\). By \ref{in:finite} there are finitely many loops of diameter at least \(\delta/2\) in \(\Gamma\). For large \(n\) they are matched with loops of \(\Gamma_n\), their \emph{partners}, which converge to them uniformly. The partner is in \(\Gb_n\) if and only if the loop is in \(\Gb\). Since the matching distance tends to \(0\), for large \(n\) every loop of \(\Gamma_n\) of diameter at least \(3\delta/4\) is the partner of one of these loops.

\emph{Order.} Let \(L\ne L'\) be loops of \(\Gamma\) of diameter at least \(\delta/2\), with partners \(\ell_n\), \(\ell'_n\). By \ref{in:finite} there is a point of \(L'\) which is not on \(L\). Winding numbers are stable under uniform convergence. So if this point is in the interior of \(L\), then \(\ell'_n\) has a point in the interior of \(\ell_n\) for large \(n\), and if it is in the exterior, then \(\ell'_n\) has a point in the exterior. Since \(\ell_n\) and \(\ell'_n\) are disjoint simple loops, only one of the two is possible, also for two different points of \(L'\). So \(L'\) does not have points both in the interior and in the exterior of \(L\), and it lies in \(L\) if and only if \(\ell'_n\) lies in \(\ell_n\) for large \(n\). A loop which lies in \(L\) has at most the diameter of \(L\). Let \(\diam L\ge\frac78\delta\). Then all loops in which \(L\) lies have partners, and for large \(n\) all loops in which \(\ell_n\) lies are partners. So \(L\) and \(\ell_n\) have the same depth for large \(n\).

\emph{Upper bound.} Suppose that \(Y(Q;\rho)\) holds for infinitely many \(n\), and let \(b\ne\{\partial\}\) be a block. The outer boundary \(\ell_n\) of a cluster \(A_n\) which satisfies the requirements of \(b\) has diameter at least \(\delta\) for large \(n\), because it surrounds points of two of the discs, or points of a disc and points close to \(\partial D\). Along a subsequence \(\ell_n\) is the partner of a fixed loop \(L\), which has odd depth, with \(L\in\Gb\) if \(\partial\in b\). Suppose that \(L\) does not serve \(B_{\rho_j^+}(z_j)\) for some \(j\in b\). If this disc is in the exterior of \(L\), then for large \(n\) the smaller disc \(B_{\rho_j}(x_j)\) is in the exterior of \(\ell_n\). If it is in the interior of a child \(L'\) of \(L\), then \(\diam L'\ge2\rho_j^+>\delta\), and for large \(n\) the smaller disc is in the interior of the partner \(\ell'_n\) of \(L'\), which lies in \(\ell_n\). So it is in the interior of a child of \(\ell_n\). In both cases \(\ell_n\) does not serve \(B_{\rho_j}(x_j)\), a contradiction to \eqref{eq:serve}. So the event in the definition of \(F^D_Q(\rho^+;z)\) holds, and the upper bound follows with Fatou's lemma.

\emph{Lower bound.} Suppose that the event in the definition of \(F^D_Q(\rho^-;z)\) holds, and let \(L\) be a loop for the block \(b\). The convex hull of \(L\) meets two of the discs, or it meets one disc and \(L\) meets \(\partial D\). So \(\diam L\ge\delta\). Its partner \(\ell_n\) has odd depth for large \(n\), so it is the outer boundary of a cluster \(A_n\), which contains a vertex of \(\lambda_n\) if \(\partial\in b\). Suppose that for some \(j\in b\) and infinitely many \(n\) the loop \(\ell_n\) does not serve \(B_{\rho_j-2\varepsilon_n}(x_j)\). If this disc is in the exterior of \(\ell_n\) for infinitely many \(n\), then no point of \(B_{\rho_j^-}(z_j)\) is on \(L\) or in the interior of \(L\), because the closure of this disc is in the open disc \(B_{\rho_j}(z_j)\). So \(L\) does not serve it. Otherwise \(B_{\rho_j-2\varepsilon_n}(x_j)\) is in the interior of a child \(\ell'_n\) of \(\ell_n\) for infinitely many \(n\). Then \(\diam\ell'_n\ge\delta\), and along a subsequence \(\ell'_n\) is the partner of a fixed loop \(L'\) with \(\diam L'\ge\delta\), which lies in \(L\). It is a child of \(L\). Indeed, if \(L'\) lies in a loop \(L''\) which lies in \(L\), then \(\diam L''\ge\delta\), and for large \(n\) the loop \(\ell'_n\) lies in the partner of \(L''\), which lies in \(\ell_n\). But \(\ell'_n\) is a child of \(\ell_n\). The disc \(B_{\rho_j^-}(z_j)\) is in the interior of \(L'\), and again \(L\) does not serve it. This is a contradiction. So for large \(n\) the cluster \(A_n\) has a vertex in every \(B_{\rho_j}(x_j)\) by \eqref{eq:serve}, and \(Y(Q;\rho)\) holds.
\end{proof}

\paragraph{The wired model on dual domains.} Let \(G\) be a discrete domain in the dual lattice of \(\varepsilon\Z^2\), with free boundary conditions, and let \(S(G)\) be the set of vertices of \(\varepsilon\Z^2\) inside its boundary loop. The dual of the free model on \(G\) is the wired model \(\wir_{S(G)}\). Its clusters are the cluster of \(\out\) and the clusters in the holes of the clusters of \(G\). So they correspond to the loops of even depth of the free model, where \(L_\partial\) corresponds to the cluster of \(\out\). Let \(F^{\mathrm w,D}_Q(\rho;z)\) be the probability for the nested \(\CLE_\kappa\) in \(D\) that for every block \(b\ne\{\partial\}\) there is a loop \(L\) of even depth, \(L_\partial\) included, which serves \(B_{\rho_j}(z_j)\) for all \(j\in b\setminus\{\partial\}\), with \(L=L_\partial\) if \(\partial\in b\).

\begin{lemma}\label{le:sandw}
Let \(G_n\) be discrete domains in the dual lattice of \(\varepsilon_n\Z^2\) which converge to \(D\). Then Lemma~\ref{le:sand} holds for \(\wir_{S(G_n)}\) and \(F^{\mathrm w,D}_Q\).
\end{lemma}

\begin{proof}
The proof is the same, with \(L_\partial\) for \(\partial D\) as the partner of \(L_\partial\) for \(G_n\). In \eqref{eq:serve} the constant \(2\) may have to be replaced by a larger one.
\end{proof}

For the disc and \(m=1\) we have \(F^{\mathrm w,\D}_{\tQ}(\rho;0)=a(\rho)\), with the function \(a\) of \ref{in:ssw}: \(L_\partial\) serves \(B_\rho(0)\) if and only if no outermost loop has \(B_\rho(0)\) in its interior.

\section{Existence and covariance of the limits}\label{sec:cov}

In this section the wired model is taken on sets \(S(G_n)\) as in Lemma~\ref{le:sandw}. The set \(U_\varepsilon\) is of this kind for \(D=\D\): the union of the closed squares of side \(\varepsilon\) centred at the points of \(U_\varepsilon\) is bounded by a simple loop of the dual lattice, which converges to the unit circle. We write \(F\) for \(F^D_Q\) or \(F^{\mathrm w,D}_Q\), and \(\phi\) for the corresponding measure \(\free_n\) or \(\wir_{S(G_n)}\).

\paragraph{Existence.} Fix \(z\) and \(s\). The functions \(\rho\mapsto F(s\rho;z)\) and \(\rho\mapsto a(s_j\rho)\) are monotone. So there is a countable set \(N\) such that they are continuous at every \(\rho\notin N\). For small \(\rho\notin N\) Lemmas~\ref{le:sand} and~\ref{le:sandw} give \(\phi[Y(Q;s\rho)]\to F(s\rho;z)\) and \(a_n(s_j\rho)\to a(s_j\rho)\). By Lemma~\ref{le:factor} all limit points of \(\phi[C(Q)]/\varpi_n^m\) are equal to \(F(s\rho;z)/\prod_ja(s_j\rho)\) up to a factor \(1+O((\rho/d)^c)\). Here \(F(s\rho;z)>0\), since for fixed \(\rho\) the probability that all \(B_j\) and the boundary are connected is bounded below. This follows by positive association from \cite[Theorem~1.2]{DMT}, which we use also for a quad with one side on \(\lambda_n\). Its extremal distance is bounded, since \(\lambda_n\) converges to \(\partial D\). We let \(\rho\to0\) and see that the limit exists, that it is positive and finite, and that
\begin{equation}\label{eq:limit}
\lim_{n\to\infty}\frac{\phi[C(Q)]}{\varpi_n^m}=\lim_{\rho\to0,\ \rho\notin N}\frac{F(s\rho;z)}{\prod_{j}a(s_j\rho)}\qquad\text{for every }s\in(0,\infty)^m.
\end{equation}
The right side does not depend on the approximations, and the left side does not depend on \(s\). We call the limit \(P^D_Q(z)\) or \(W^D_Q(z)\).

\paragraph{The exponent.} For \(r>0\) let \(\tau(r)=W^{r\D}_{\tQ}(0)\). By scaling \(F^{\mathrm w,r\D}_{\tQ}(\rho;0)=a(\rho/r)\). So \eqref{eq:limit} gives \(\tau(r)=\lim a(\rho/r)/a(\rho)\in(0,\infty)\), as \(\rho\to0\) outside a countable set which depends on \(r\). For \(r,r'>0\)
\[
\frac{a(\rho/(rr'))}{a(\rho)}=\frac{a(\rho/(rr'))}{a(\rho/r)}\cdot\frac{a(\rho/r)}{a(\rho)},
\]
so \(\tau(rr')=\tau(r)\tau(r')\). Since \(\tau\) is non-increasing, \(\tau(r)=r^{-\xi'}\) for some \(\xi'\ge0\). For all \(\rho\) outside a countable set we get \(a(2^{-k-1}\rho)/a(2^{-k}\rho)\to2^{-\xi'}\) as \(k\to\infty\), and so \(a(2^{-k}\rho)=2^{-k\xi'+o(k)}\). By \ref{in:ssw} \(\xi'=\xi\). Moreover
\begin{equation}\label{eq:rv}
\lim_{\rho\to0}\frac{a(s\rho)}{a(\rho)}=s^{\xi}\qquad\text{for every }s>0,
\end{equation}
now without exceptions. Indeed, let \(\eta>0\) be small. For every \(\rho\) there are \(\rho'\in(\rho,(1+\eta)\rho)\) and \(\rho''\in((1-\eta)\rho,\rho)\) outside any given countable set, and by monotonicity
\[
\frac{a(s(1-\eta)\rho')}{a(\rho')}\le\frac{a(s\rho)}{a(\rho)}\le\frac{a(s(1-\eta)^{-1}\rho'')}{a(\rho'')},
\]
because \((1-\eta)\rho'\le(1-\eta^2)\rho<\rho<(1-\eta)^{-1}\rho''\). We let \(\rho\to0\) and then \(\eta\to0\). In the same way, by \eqref{eq:rv} and the monotonicity of \(F\), \eqref{eq:limit} holds as \(\rho\to0\) without exceptions.

Finally \(\wir_{\varepsilon\Z^2\cap r\D}[0\conn\out]=\varpi(\varepsilon/r)\) by scaling, so \(\varpi(\varepsilon/r)/\varpi(\varepsilon)\to r^{-\xi}\) as \(\varepsilon\to0\). For \(r=2\) this gives \(\varpi(2^{-k}\varepsilon)=2^{-k\xi+o(k)}\), uniformly in \(\varepsilon\in[\frac12,1]\), if we use that \(\varpi\) is bounded below on compact subsets of \((0,1]\), by finite energy. Hence \(\varpi(\varepsilon)=\varepsilon^{\xi+o(1)}\).

\paragraph{Continuity.} Let \(\rho\notin N\) be small, let \(|z'_j-z_j|\le\eta\) for all \(j\), and let \(x_j\to z'_j\). For a number \(t\) let \(s\rho+t\) be the vector with entries \(s_j\rho+t\). By Lemmas~\ref{le:sand} and~\ref{le:sandw} all limit points of \(\phi[Y(Q;s\rho)]\) are in
\[
\bigl[F(s\rho-\eta;z'),F(s\rho+\eta;z')\bigr]\subset\bigl[F(s\rho-2\eta;z),F(s\rho+2\eta;z)\bigr].
\]
By Lemma~\ref{le:factor} the limit at \(z'\), multiplied by \(\prod_ja(s_j\rho)\), is in this interval up to a factor \(1+O((\rho/d)^c)\), uniformly in \(z'\) close to \(z\). Since \(F(\cdot;z)\) is monotone in every radius and \(F(s\,\cdot\,;z)\) is continuous at \(\rho\), both ends of the interval tend to \(F(s\rho;z)\) as \(\eta\to0\). We let \(\eta\to0\) and then \(\rho\to0\). So \(P^D_Q\) and \(W^D_Q\) are continuous.

\paragraph{Covariance.} Let \(f:D\to D'\) be conformal. It extends to a homeomorphism of the closures, and then to an orientation-preserving homeomorphism of the plane. So \(f\) maps interiors of loops to interiors, \(f(\Gamma)\) is a nested \(\CLE_\kappa\) in \(D'\), depths, children, \(L_\partial\) and \(\Gb\) are preserved, and \(L\) serves \(B\) if and only if \(f(L)\) serves \(f(B)\), with the same definition for sets which are not discs. Let \(s_j=|f'(z_j)|\). For \(\eta>0\) and small \(\rho\) the set \(f(B_\rho(z_j))\) lies between the discs of radius \((1-\eta)s_j\rho\) and \((1+\eta)s_j\rho\) around \(f(z_j)\). With \(\mathbf 1=(1,\dots,1)\) and \(F'\) for the domain \(D'\) we get
\[
F'((1-\eta)s\rho;f(z))\le F(\rho\mathbf 1;z)\le F'((1+\eta)s\rho;f(z)).
\]
Divide by \(a(\rho)^m\) and let \(\rho\to0\). By \eqref{eq:limit} for \(D\) and \(D'\) and by \eqref{eq:rv} the limit \(P^D_Q(z)\) lies between \(((1\pm\eta)^{m}\prod_js_j)^{\xi}P^{D'}_Q(f(z))\). For \(\eta\to0\) we get \(P^D_Q(z)=\prod_j|f'(z_j)|^{\xi}P^{D'}_Q(f(z))\), and in the same way the formula for \(W\).

\section{The wired model in general domains}\label{sec:wired}

\begin{lemma}\label{le:mono}
Let \(S\subset S'\) be finite sets of vertices of \(\varepsilon\Z^2\), and \(x_1,\dots,x_m\in S\). Then \(\wir_S[C(Q)]\ge\wir_{S'}[C(Q)]\).
\end{lemma}

\begin{proof}
The model on \(S\) is the model on \(S'\) with the vertices of \(S'\setminus S\) also identified with \(\out\), up to edges which then join \(\out\) to itself. More identifications increase the measure stochastically. They also increase the event, since vertices which are in one cluster remain in one cluster. The event is increasing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For \(P\) and for \(\varpi\) everything has been proved in Section~\ref{sec:cov}. For the wired model let \(D_n\to D\). Take Jordan domains \(D_k^-\) and \(D_k^+\) with \(\cl{D_k^-}\subset D\) and \(\cl D\subset D_k^+\), whose boundaries converge to \(\partial D\) uniformly up to reparametrization as \(k\to\infty\). For fixed \(k\) let \(G_n^\pm\) be discrete domains in the dual lattice of \(\varepsilon_n\Z^2\) which converge to \(D_k^\pm\). For large \(n\) we have \(S(G_n^-)\subset S_n\subset S(G_n^+)\). By Lemma~\ref{le:mono} and Section~\ref{sec:cov}
\[
W^{D_k^+}_Q(z)\le\liminf_n\frac{\wir_n[C(Q)]}{\varpi_n^m}\le\limsup_n\frac{\wir_n[C(Q)]}{\varpi_n^m}\le W^{D_k^-}_Q(z).
\]
Let \(f_k:D\to D_k^\pm\) be the conformal map with \(f_k(z_1)=z_1\) and \(f_k'(z_1)>0\). As \(k\to\infty\), \(f_k\) and \(f_k'\) converge to the identity and to \(1\), uniformly on compact subsets of \(D\) \cite[Section~1.4]{Pom}. By covariance and continuity
\[
W^{D_k^\pm}_Q(z)=\prod_{j=1}^m|f_k'(f_k^{-1}(z_j))|^{-\xi}\,W^D_Q(f_k^{-1}(z))\longrightarrow W^D_Q(z).
\]
So \(\wir_n[C(Q)]/\varpi_n^m\to W^D_Q(z)\), where \(W^D_Q\) is the function of Section~\ref{sec:cov}.
\end{proof}

\section{The probability of a connection to the boundary}\label{sec:one}

\begin{proof}[Proof of Theorem~\ref{th:one}]
Let \(f:D\to\D\) be conformal with \(f(z)=0\). Then \(|f'(z)|=\CR(z,D)^{-1}\). By Theorem~\ref{th:main} \(W^D_{\tQ}(z)=\CR(z,D)^{-\xi}\,W^\D_{\tQ}(0)\) and \(P^D_{\tQ}(z)=\CR(z,D)^{-\xi}P^\D_{\tQ}(0)\). By the definition of \(\varpi_n\) we have \(W^\D_{\tQ}(0)=1\). It remains to show that \(P^\D_{\tQ}(0)=c(q)\).

Let \(\Gamma\) be a nested \(\CLE_\kappa\) in \(\D\), with \(L_0\), \(V\) and \(\cT\) as in \ref{in:asyz}. By \eqref{eq:limit}
\[
P^\D_{\tQ}(0)=\lim_{\rho\to0}\frac{F(\rho)}{a(\rho)},\qquad F(\rho)=F^\D_{\tQ}(\rho;0)=\Prob[\text{a loop of odd depth in }\Gb\text{ serves }B_\rho(0)].
\]
All loops in \(\Gb\) are outermost. Indeed, if \(L\in\Gb\) lies in \(L'\), then a point of \(L\cap\partial\D\) is not in the exterior of \(L'\) and not in the interior, which is contained in \(\D\). So it is on \(L'\), in contradiction to \ref{in:once}.

\emph{Loops which meet \(B_\rho(0)\).} Let \(R_\rho\) be the event that a loop in \(\Gb\) meets \(B_\rho(0)\). We claim that
\begin{equation}\label{eq:two}
\Prob[R_\rho]\le C\rho^{c}\,a(\rho).
\end{equation}
Let \(D_n\) converge to \(\D\). By Theorem~\ref{th:loops} \(\Prob[R_\rho]\) is at most the lower limit of the \(\free_n\)-probability that a loop \(\ell\in\Gb_n\) meets \(B_\rho(0)\). If this happens, then the cluster surrounded by \(\ell\) joins \(B_{2\rho}(0)\) to \(\lambda_n\). Moreover \(\ell\) runs from \(B_\rho(0)\) to a point close to \(\lambda_n\). The edges next to \(\ell\) on its outer side are closed, or they are not edges of \(D_n\). So there is a dual-open crossing of \(\Lambda_{1/2}(0)\setminus\Lambda_{2\rho}(0)\). The first event is increasing and the second one is decreasing. By positive association and \eqref{eq:arm} the probability of both is at most \(C\rho^c\,\free_n[B_{2\rho}(0)\conn\lambda_n]\). By comparison with the wired model in the disc of radius \(\frac12\) and Lemma~\ref{le:sandw}, the upper limit of \(\free_n[B_{2\rho}(0)\conn\lambda_n]\) is at most \(a(6\rho)\), and \(a(6\rho)\le Ca(\rho)\) by \ref{in:ssw}. This proves \eqref{eq:two}.

\emph{Reduction to \(L_0\).} Suppose that a loop \(L\in\Gb\) serves \(B_\rho(0)\), and that \(R_\rho\) does not occur. Then \(L\) does not meet \(B_\rho(0)\), and the disc is not in the exterior of \(L\), so it is in the interior of \(L\). As \(L\) is outermost, \(L=L_0\). So \(\cT\) occurs and \(B_\rho(0)\subset V\). Conversely, suppose that \(\cT\) occurs and \(B_\rho(0)\subset V\). A child of \(L_0\) with \(0\) in its interior is contained in \(\cl V\) by \ref{in:rec}, because a loop in the closure of another component of the interior of \(L_0\) does not wind around \(0\). So it is an outermost loop of the ensemble in \(V\), and the converse holds too. By \ref{in:rec}, given \(L_0\), the loop \(L_0\) serves \(B_\rho(0)\) with probability
\[
a_V(\rho)=F^{\mathrm w,V}_{\tQ}(\rho;0),
\]
the probability that no outermost loop of a \(\CLE_\kappa\) in \(V\) has \(B_\rho(0)\) in its interior. With \eqref{eq:two} it follows that
\[
F(\rho)=\E\bigl[1_{\cT}\,1\{B_\rho(0)\subset V\}\,a_V(\rho)\bigr]+O(\rho^c\,a(\rho)).
\]

\emph{The limit.} For a fixed domain \(V\) we have \(a_V(\rho)/a(\rho)\to W^V_{\tQ}(0)=\CR(0,V)^{-\xi}\) by \eqref{eq:limit}. To exchange limit and expectation we need a bound. Let \(B_\rho(0)\subset V\), let \(d_V=\dist(0,\partial V)\ge\rho\), and let \(g:V\to\D\) be conformal with \(g(0)=0\). By the Schwarz lemma on \(B_{d_V}(0)\) and Koebe's theorem \(|g(w)|\le|w|/d_V\le4|w|/\CR(0,V)\) for \(|w|<d_V\). So \(g(B_\rho(0))\subset B_{4\rho/\CR(0,V)}(0)\). By conformal invariance and \ref{in:ssw}
\[
a_V(\rho)\le a\bigl(4\rho/\CR(0,V)\bigr)\le C\rho^{\xi}\CR(0,V)^{-\xi}\le C\,a(\rho)\CR(0,V)^{-\xi}.
\]
We have \(\xi=\frac{8-\kappa}8\cdot\frac{3\kappa-8}{4\kappa}<1-\frac\kappa8\), so \(\E[\CR(0,V)^{-\xi}1_{\cT}]<\infty\) by \ref{in:asyz}. By dominated convergence
\[
P^\D_{\tQ}(0)=\E\bigl[\CR(0,V)^{-\xi}1_{\cT}\bigr].
\]

\emph{The value.} For \(\mu=-\xi\) the number \(h\) in \ref{in:asyz} satisfies \(h^2=(\kappa-4)^2+\frac14(8-\kappa)(3\kappa-8)=\frac{\kappa^2}4\), so \(h=\frac\kappa2\). Moreover \(2\cos(\pi\frac{\kappa-4}\kappa)=-2\cos\frac{4\pi}\kappa=\sqrt q\) and \(\sin\frac{\pi\kappa}8=\cos\frac{\pi(\kappa-4)}8\). So the formula gives
\[
P^\D_{\tQ}(0)=\sqrt q\,\frac{\sin(\pi(\kappa-4)/8)}{\sin(\pi\kappa/8)}=\sqrt q\,\tan\frac{\pi(\kappa-4)}8=c(q).\qedhere
\]
\end{proof}

Corollary~\ref{co:ratio} follows from Theorems~\ref{th:main} and~\ref{th:one}, because \(\CR(f(z),D')=|f'(z)|\CR(z,D)\).

As a check of \(c(q)\) we computed the ratio of the two probabilities at the centre of an infinite strip with \(3\), \(5\), \(7\) and \(9\) rows by exact transfer matrices. For \(q=1\) it is \(1\). For other \(q\) the convergence is slow, more so for larger \(q\). For \(q=2\) and seven rows the ratio is \(0.884\), for \(q=3\) and nine rows it is \(0.748\). We fitted \(c+Aw^{-\nu}+Bw^{-2\nu}\) to three consecutive widths, where \(w\) is the number of rows plus \(0\), \(1\) or \(2\). The exponent \(\nu=\frac\kappa2-2\) is a guess, not derived. For \(q=\frac32\) and \(q=2\) the values of \(c\) are within \(2\%\) of the formula. For \(q=3\) they are between \(0.50\) and \(0.72\), so this is only a rough check of the value \(0.563\).

\section{The Potts model}\label{sec:potts}

\begin{proof}[Proof of Theorem~\ref{th:potts}]
We use the Edwards--Sokal coupling \cite{Grimmett}. Let \(q=3\).

\emph{Free boundary conditions.} Given the clusters of \(\free_n\), the clusters have independent uniform spins. For a partition \(\Pi\) of \(\{1,\dots,m\}\) let \(E(\Pi)\) be the event that \(x_i\) and \(x_j\) are in the same cluster if and only if \(i\) and \(j\) are in the same block of \(\Pi\). Then
\begin{equation}\label{eq:sum}
\E\Bigl[\prod_j\sigma_{x_j}^{k_j}\Bigr]=\sum_\Pi\free_n[E(\Pi)],
\end{equation}
where the sum is over all \(\Pi\) such that \(\sum_{j\in b}k_j\) is divisible by \(3\) for every block \(b\). We call these partitions neutral. They have no block with one element, since \(k_j\in\{1,2\}\), and a partition which is coarser than a neutral one is neutral. For a neutral \(\Pi\) let \(C(\Pi)\) be the event of Theorem~\ref{th:main} for the partition \(\Pi\cup\{\{\partial\}\}\). Then \(\free_n[C(\Pi)]=\sum_{\Pi'\ge\Pi}\free_n[E(\Pi')]\), with the sum over all \(\Pi'\) which are coarser than \(\Pi\) or equal to \(\Pi\). By M\"obius inversion \(\free_n[E(\Pi)]\) is a linear combination of the numbers \(\free_n[C(\Pi')]\), \(\Pi'\ge\Pi\), with fixed coefficients. By Theorem~\ref{th:main} the limits of \(\varpi_n^{-m}\free_n[E(\Pi)]\) exist and are covariant with exponent \(\xi=\frac2{15}\). If \(\sum_jk_j\) is divisible by \(3\), the partition with one block is neutral. For this partition \(E(\Pi)=C(\Pi)\), so its term has a positive limit, and all other terms in \eqref{eq:sum} are non-negative. If \(\sum_jk_j\) is not divisible by \(3\), there is no neutral partition.

\emph{Fixed boundary conditions.} Here the model is coupled to \(\wir_n\). The cluster of \(\out\) has spin \(0\), and the other clusters have independent uniform spins. So \eqref{eq:sum} holds for \(\wir_n\), with the sum over the partitions of \(\{1,\dots,m,\partial\}\) for which \(\sum_{j\in b}k_j\) is divisible by \(3\) for every block \(b\) which does not contain \(\partial\). Again no \(\{j\}\) with \(j\le m\) is a block, and coarser partitions have the same property. The rest is as before. The partition with one block is always allowed, so the limit is positive. For \(m=1\) it is \(W^D_{\tQ}(z_1)=\CR(z_1,D)^{-2/15}\) by Theorem~\ref{th:one}.
\end{proof}

For \(q=2\) and \(\sigma_x=\pm1\) the same proof gives the correlations of the critical Ising model with free and with plus boundary conditions, with exponent \(\frac18\). These limits, with explicit formulas and the normalization \(\varepsilon^{1/8}\), are due to \cite{CHI} for plus boundary conditions.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments, run the numerical check in Section~\ref{sec:one} and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}